\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ket}[1]{|#1\rangle}

\newcommand{\ketbra}[2]{|#1\rangle\langle #2|}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Dmax}{\Delta e_{\max}}

\title{One-copy error mitigation of local depolarizing noise: the optimal exponent}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle

\begin{abstract}
An unbiased error-mitigation protocol estimates $\tr(A\psi)$ from noisy copies of an ideal state $\psi$, and its sampling cost is governed by the spread of its estimator. For one layer of local depolarizing noise of rate $\eps$ on $n$ qubits, probabilistic error cancellation has spread $\gamma^n$ with $\gamma=(1+\eps/2)/(1-\eps)$. The best explicit lower bound known to us is $(1-\eps)^{-1}/\sqrt{2n\ln2}$.\\
The optimal spread of an unbiased one-copy protocol, whose measurement may depend on the observable, is exactly $S_n=\max\norm{(\cD^{-1})^{\otimes n}(\psi-\phi)}_1/2$ over orthogonal pure states, and the eigenbasis measurement attains it. For $\eps<0.2888$ it is $\Theta(\gamma^n)$, so probabilistic error cancellation has the optimal exponent. The lower bound uses stabilizer states and a random-coding argument on syndrome classes.\\
For circuits of $L$ noisy layers, the worst case over circuits is $\Theta(\gamma^{nL})$ for fixed $L$ with $L\,(h(p)+p\log_23)<1$, where $p=3\eps/(2(2+\eps))$; for $\eps=0.01$ this covers every $L\le13$. For every $L$ the optimal spread is at most $2^{(n-1)/2}(1-\eps)^{-nL}$, so for $L\ge70$ at $\eps=0.01$ probabilistic error cancellation has an exponentially larger spread than the optimum. Amplitude damping is treated in the same way. Proofs are written out; the coefficient and counting steps are machine-checked in Lean~4.
\end{abstract}

\section{Introduction}

Error mitigation estimates the expectation value $\tr(A\psi)$ of an observable $A$ in an ideal state $\psi$ from measurements of noisy copies of $\psi$, at the price of more samples. A protocol is unbiased if its output has the expectation $\tr(A\psi)$. By Hoeffding's inequality, $(\Dmax/\delta)^2\log(2/\eta)$ samples suffice for accuracy $\delta$ with probability $1-\eta$, where $\Dmax$ is the spread of the estimator, so the spread is the measure of cost used in~\cite{Tak22}.

For one layer of local depolarizing noise $\cD(\rho)=(1-\eps)\rho+\eps I/2$ on each of $n$ qubits, probabilistic error cancellation has spread $\gamma^n$ with
\[
\gamma=\frac{1+\eps/2}{1-\eps},
\]
see~\cite{Tak22,TBG17,EBL18}. In~\cite[Theorem~1]{Tak22} the spread of every protocol is bounded below by a maximum over pairs of states, and for local depolarizing noise~\cite[Theorem~3]{Tak22} makes it explicit as $(1-\eps)^{-1}/\sqrt{2n\ln2}$ for one layer. This paper shows that the maximum of~\cite[Theorem~1]{Tak22} is the exact optimum for one-copy protocols (Proposition~\ref{prop:opt}), and evaluates it: it grows as $\gamma^n$ when $\eps<0.2888$, so probabilistic error cancellation has the optimal exponent even against protocols whose measurement is tailored to the observable (Theorem~\ref{thm:one}).

For circuits of $L$ layers,~\cite[Theorem~3]{Tak22} gives $(1-\eps)^{-L}/\sqrt{2n\ln2}$, and~\cite{Tak22} remarks that growth exponential in the number of gates $nL$ can be expected in many practical cases. For layers drawn from a unitary $2$-design, the sample count of every unbiased estimator grows on average exponentially in $n$ and $L$~\cite[Theorem~2]{TSY22}, of order $(1+2\eps)^{nL}$ up to the constant in~\cite[Eq.~(8)]{TSY22}. Here the worst case over circuits of $L$ layers is shown to grow as $\gamma^{nL}$, for fixed $L$ as $n\to\infty$, whenever $L\,(h(p)+p\log_23)<1$ (Theorem~\ref{thm:layers}), for instance for every depth $L\le13$ at $\eps=0.01$. For large depth a Hilbert-Schmidt argument gives a smaller exponent (Proposition~\ref{prop:deep}).

\subsection{Results}

Write $q=1-\eps$ and $\gamma=(1+\eps/2)/q$. Let $S_n$ be the optimal maximum spread of an unbiased one-copy protocol for one layer of local depolarizing noise on $n$ qubits (Section~\ref{sec:setting}).

\begin{itemize}
\item \textbf{Exact optimum (Proposition~\ref{prop:opt}).} $S_n=\max_{\psi\perp\phi}\norm{(\cD^{-1})^{\otimes n}(\psi-\phi)}_1/2$, attained by measuring $(\cD^{-1})^{\otimes n}(A)$ in its eigenbasis. Moreover $S_n\ge q^{-n}$ for every $n$.
\item \textbf{Optimal exponent (Theorem~\ref{thm:one}).} $\gamma^{n-1}(2P(\rho)-1)/q\le S_n\le\gamma^n$ for every stabilizer state $\rho$ on $n-1$ qubits, with $P(\rho)\to1$ along suitable states when $\eps<\eps^*=0.28883$. Hence $S_n=\Theta(\gamma^n)$ and $\lim S_n^{1/n}=\gamma$ for $\eps<\eps^*$.
\item \textbf{Layers (Theorem~\ref{thm:layers}).} The maximum over circuits of $L$ layers of the optimal spread is $\Theta(\gamma^{nL})$ for fixed $L$ with $L\,(h(p)+p\log_23)<1$, for example every $L\le13$ at $\eps=0.01$ and every $L\le99$ at $\eps=0.001$.
\item \textbf{Deep circuits (Proposition~\ref{prop:deep}).} The optimal spread is at most $2^{(n-1)/2}q^{-nL}$ for every $L$, so the optimal rate is below $\gamma$ for $L\ge70$ at $\eps=0.01$ and tends to $q^{-1}$ as $L\to\infty$. Corollary~\ref{cor:blocks} extends Theorem~\ref{thm:layers} to larger depths.
\item \textbf{Amplitude damping (Proposition~\ref{prop:ad}).} For one layer of amplitude damping with rate $g$, the optimal spread is $\Theta\bigl(((1+g)/(1-g))^n\bigr)$ at every $g$.
\end{itemize}

Table~\ref{tab:results} compares the two main bounds with the previous ones. Proofs are written out in full. The coefficient and counting steps are checked in Lean~4 (Section~\ref{sec:lean}); the operator-level steps are proved on paper. Section~\ref{sec:num} lists numerical observations for small $n$ and for random stabilizer states, and Section~\ref{sec:scope} states the scope.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright}p{3.3cm}>{\raggedright}p{5.4cm}>{\raggedright\arraybackslash}p{5.9cm}@{}}
\toprule
Optimal maximum spread of an unbiased one-copy protocol & Previous best bound & This paper\\
\midrule
$n$ qubits, one layer of local depolarizing noise &
at least the maximum over pairs of states of~\cite[Theorem~1]{Tak22}, explicitly $(1-\eps)^{-1}/\sqrt{2n\ln2}$~\cite[Theorem~3]{Tak22}; at most $\gamma^n$ by probabilistic error cancellation~\cite{Tak22,TBG17,EBL18} &
exactly $S_n$, the maximum of~\cite[Theorem~1]{Tak22}, which is attained (Prop.~\ref{prop:opt}); $\Theta(\gamma^n)$ for $\eps<\eps^*=0.28883$, so $\lim S_n^{1/n}=\gamma$ (Thm.~\ref{thm:one}); $S_n\ge q^{-n}$ for every $n$ and $S_3\ge(3-q^2)/(2q^3)$\\[6pt]
worst case over $n$-qubit circuits of $L$ unitary layers, each followed by local depolarizing noise &
at least $(1-\eps)^{-L}/\sqrt{2n\ln2}$~\cite[Theorem~3]{Tak22}; for layers from a unitary $2$-design, on average a sample count of order $(1+2\eps)^{nL}$, so a spread of order $(1+2\eps)^{nL/2}$, implied by~\cite[Eq.~(8)]{TSY22}; at most $\gamma^{nL}$ by probabilistic error cancellation~\cite{TBG17,EBL18} &
$\Theta(\gamma^{nL})$ for fixed $L$ with $L\,(h(p)+p\log_23)<1$, for example every $L\le13$ at $\eps=0.01$ and every $L\le99$ at $\eps=0.001$ (Thm.~\ref{thm:layers}); at most $2^{(n-1)/2}q^{-nL}$ for every $L$, so the optimal rate is below $\gamma$ for $L\ge70$ at $\eps=0.01$ and tends to $q^{-1}$ (Prop.~\ref{prop:deep})\\
\bottomrule
\end{tabular}
\caption{Bounds on the optimal maximum spread. Here $p=3\eps/(2(2+\eps))$ and $h$ is the binary entropy.}
\label{tab:results}
\end{table}

\section{Setting}\label{sec:setting}

The device outputs $\cD^{\otimes n}(\psi)$ with $\cD(\rho)=(1-\eps)\rho+\eps I/2$ on each qubit, for an arbitrary $n$-qubit state $\psi$. A \emph{one-copy protocol}, a $(1,1)$-protocol in the framework of~\cite{Tak22}, receives an observable $A$ with $-I/2\le A\le I/2$, measures one copy of $\cD^{\otimes n}(\psi)$ with a POVM $\{M_i\}$ that may depend on $A$, and outputs a value $e_A(i)$. It is \emph{unbiased} if
\[
\sum_ie_A(i)\,\tr\bigl(M_i\,\cD^{\otimes n}(\psi)\bigr)=\tr(A\psi)\quad\text{for every }\psi .
\]
Its \emph{maximum spread} is
\[
\Dmax=\max_A\Bigl(\max_ie_A(i)-\min_ie_A(i)\Bigr).
\]
Probabilistic error cancellation fits this class: its Pauli corrections act after the noise and before the measurement. Write
\[
q=1-\eps,\qquad\gamma=\frac{1+\eps/2}{q},\qquad S_n=\max_{\psi\perp\phi}\tfrac12\norm{(\cD^{-1})^{\otimes n}(\psi-\phi)}_1,
\]
where the maximum runs over orthogonal pure $n$-qubit states.

\paragraph{Layered circuits.} For unitary layers $U_1,\dots,U_L$ on $n$ qubits, each followed by $\cD^{\otimes n}$, the device outputs
\[
\cN(\psi)=\cD^{\otimes n}\bigl(U_L\cdots\cD^{\otimes n}(U_1\psi U_1^\dagger)\cdots U_L^\dagger\bigr)
\]
for an arbitrary input state $\psi$, and the target is $\tr(AU\psi U^\dagger)$ with $U=U_L\cdots U_1$. Unbiasedness and the maximum spread are defined as above; $L=1$ and $U_1=I$ is the setting above. Write $S(U_1,\dots,U_L)$ for the optimal maximum spread.

\section{One layer: the optimal one-copy spread}\label{sec:one}

\begin{proposition}\label{prop:opt}
Every unbiased one-copy protocol has $\Dmax\ge S_n$, and measuring $(\cD^{-1})^{\otimes n}(A)$ in its eigenbasis attains $\Dmax=S_n$. The value $S_n$ equals the maximum of $D_{\mathrm{tr}}(\rho,\sigma)/D_{\mathrm{tr}}(\cD^{\otimes n}(\rho),\cD^{\otimes n}(\sigma))$ over states, so the lower bound is~\cite[Theorem~1]{Tak22} for one copy and zero bias, and this proposition shows that it is attained.
\end{proposition}

\begin{proof}
Put $O_A=\sum_ie_A(i)M_i$. Unbiasedness for every $\psi$ means $\tr(O_A\cD^{\otimes n}(\psi))=\tr(A\psi)$. Since $\cD$ is self-adjoint and invertible, $O_A=(\cD^{-1})^{\otimes n}(A)$. From $\sum_iM_i=I$ and $M_i\ge0$ we get $(\min_ie_A(i))I\le O_A\le(\max_ie_A(i))I$, so the spread of $e_A$ is at least the eigenvalue spread of $O_A$, with equality for the eigenbasis measurement. The eigenvalue spread of $O_A$ is the maximum of $\tr(O_A(\rho-\sigma))=\tr\bigl(A\,(\cD^{-1})^{\otimes n}(\rho-\sigma)\bigr)$ over states $\rho,\sigma$, and the maximum over $-I/2\le A\le I/2$ of this is $\norm{(\cD^{-1})^{\otimes n}(\rho-\sigma)}_1/2$. This function is convex in $\rho-\sigma$, so it is maximal at orthogonal pure states. Finally, every traceless Hermitian $X$ is a multiple of $\cD^{\otimes n}(\rho-\sigma)$ for some states $\rho,\sigma$, so $S_n=\sup_X\norm{(\cD^{-1})^{\otimes n}X}_1/\norm{X}_1$ over traceless $X$, which is the maximum in~\cite[Theorem~1]{Tak22}.
\end{proof}

For $n=1$ this gives $1/(1-\eps)$, attained by measuring $(A-(\eps/2)\tr(A)I)/(1-\eps)$, a rescaled and shifted $A$. For a single $d$-dimensional depolarizing channel the same measurement with $\eps/d$ in place of $\eps/2$ attains the value $1/(1-\eps)$ of~\cite[Eq.~(13)]{Tak22}. The pair $(\mathrm{GHZ}^+,\mathrm{GHZ}^-)$ gives $S_n\ge(1-\eps)^{-n}$ for every $n$, since their difference has only Pauli components of weight $n$ (see the proof of Proposition~\ref{prop:deep}).

Probabilistic error cancellation rests on the Pauli decomposition of the inverse. On one qubit,
\[
\cD^{-1}=\sum_{E\in\{I,X,Y,Z\}}c_E\,E(\cdot)E^\dagger,\qquad c_I=\frac{1+3/q}{4},\quad c_X=c_Y=c_Z=\frac{1-1/q}{4},
\]
with $c_X<0$ for every $0<\eps<1$, and $\sum_E|c_E|=\gamma$. On $n$ qubits the coefficients of the Pauli strings are products, and the sum of their absolute values is $\gamma^n$. Normalizing, $|c_E|/\gamma^n=\Pr(E)$ for the law under which every qubit carries $I$ with probability $1-p$ and each of $X,Y,Z$ with probability $p/3$, where
\[
p=\frac{3\eps}{2(2+\eps)}.
\]
Write $h$ for the binary entropy and $H=h(p)+p\log_23$ for the entropy of this single-qubit law. Since $H$ increases with $p$ on the range of $p$ that occurs, $H<1$ holds exactly for $\eps<\eps^*=0.28883\ldots$, the solution of $h(p)+p\log_23=1$; this corresponds to $p<0.1893$.

\begin{theorem}\label{thm:one}
For a stabilizer state $\rho$ on $m$ qubits let $P(\rho)$ be the probability that a random Pauli error $E$ with the law above is the most likely Pauli of its syndrome, where ties are broken by a fixed rule and the syndrome of $E$ is the pattern of its commutation signs with the stabilizer group. Then for every $n$,
\[
\gamma^{n-1}\,\frac{2P(\rho)-1}{q}\;\le\;S_n\;\le\;\gamma^n
\]
for every stabilizer state $\rho$ on $n-1$ qubits. If $h(p)+p\log_23<1$, that is $\eps<\eps^*=0.28883\ldots$, there are stabilizer states with $P(\rho)\to1$, so $S_n=\Theta(\gamma^n)$ and
\[
\lim_{n\to\infty}S_n^{1/n}=\frac{1+\eps/2}{1-\eps}.
\]
\end{theorem}

\begin{proof}
\emph{Upper bound.} $(\cD^{-1})^{\otimes n}=\sum_Ec_E\,E(\cdot)E^\dagger$ over Pauli strings $E$, with $\sum_E|c_E|=\gamma^n$, and each term maps a difference of two states to an operator of trace norm at most $2$.

\emph{Lower bound.} Take $\psi=\rho\otimes\ketbra00$ and $\phi=\rho\otimes\ketbra11$. Then $(\cD^{-1})^{\otimes n}(\psi-\phi)=(\cD^{-1})^{\otimes(n-1)}(\rho)\otimes Z/q$, so $S_n\ge\norm{(\cD^{-1})^{\otimes(n-1)}(\rho)}_1/q$. Let $m=n-1$. For a stabilizer state $\rho$, $E\rho E^\dagger$ depends only on the syndrome $s$ of $E$, and these states are orthogonal for different $s$. So the eigenvalues of $(\cD^{-1})^{\otimes m}(\rho)$ are
\[
\lambda_s=\sum_{E\text{ with syndrome }s}c_E=\gamma^m\sum_{E\text{ with syndrome }s}\Pr(E)\,(-1)^{|E|},
\]
where $|E|$ is the weight. Keeping the most likely element $E^*_s$ of each syndrome class with its sign and bounding the rest by their probability gives $|\lambda_s|\ge\gamma^m(2\Pr(E^*_s)-\Pr(s))$, where $\Pr(s)$ is the probability of the class. Summing over $s$ gives $\norm{(\cD^{-1})^{\otimes m}(\rho)}_1\ge\gamma^m(2P(\rho)-1)$.

\emph{Random coding.} For a uniformly random stabilizer state, a fixed non-identity Pauli string lies in the stabilizer group with probability $(2^m-1)/(4^m-1)<2^{-m}$. The error $E$ is misidentified only if some $F\ne E$ with $\Pr(F)\ge\Pr(E)$ has the same syndrome, that is, $EF$ lies in the group. For $E$ in the typical set, $\Pr(E)\ge2^{-m(H+\delta)}$, there are at most $2^{m(H+\delta)}$ such $F$, so by the union bound the average failure probability is at most $2^{-m(1-H-\delta)}$ plus the probability of the atypical set. This tends to $0$ when $H<1$, by the argument of~\cite{BDSW96}. Hence some stabilizer states have $P(\rho)\to1$.
\end{proof}

The proof of Proposition~\ref{prop:opt} uses only that the noisy map is invertible. So for layered circuits
\[
S(U_1,\dots,U_L)=\max_{\psi\perp\phi}\tfrac12\norm{\cN^{-1}(\psi-\phi)}_1,
\]
attained by measuring $(\cN^{-1})^\dagger(U^\dagger AU)$ in its eigenbasis.

\section{Layered circuits}\label{sec:layers}

\begin{theorem}\label{thm:layers}
Let $H=h(p)+p\log_23$ with $p$ as above. Every circuit of $L$ layers on $n$ qubits has $S(U_1,\dots,U_L)\le\gamma^{nL}$. If $LH<1$, there are Clifford layers with
\[
S(U_1,\dots,U_L)\ge\gamma^{(n-1)L}\,\frac{1-o(1)}{q^L}\qquad(n\to\infty).
\]
Hence for fixed $L$ the maximum of $S$ over circuits of $L$ layers is $\Theta(\gamma^{nL})$, and its $(nL)$-th root tends to $\gamma$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} $\cN^{-1}$ is the composition of the unitary channels of $U_l^{-1}$ and $L$ copies of $(\cD^{-1})^{\otimes n}$. Expanding each copy as in Theorem~\ref{thm:one} writes $\cN^{-1}$ as a combination of unitary channels with coefficient sum $\gamma^{nL}$.

\emph{Lower bound.} Let $m=n-1$. Take $U_1=I$, let the other layers be Clifford layers acting on the first $m$ qubits, and write $W_l=U_{l+1}^\dagger$ for $l=1,\dots,L-1$, with $\cW_l$ the conjugation by $W_l$. Take $\psi-\phi=\rho\otimes Z$ for a stabilizer state $\rho$ on $m$ qubits. The last qubit contributes a factor $1/q$ per layer, so
\[
\norm{\cN^{-1}(\rho\otimes Z)}_1=\frac{2}{q^L}\,\norm{M(\rho)}_1,\qquad M=\cK\circ\cW_1\circ\cK\circ\cdots\circ\cW_{L-1}\circ\cK,\quad\cK=(\cD^{-1})^{\otimes m}.
\]
Expanding every $\cK$ gives a sum over histories $h=(E_1,\dots,E_L)$ of Pauli strings with coefficient $c_{E_1}\cdots c_{E_L}=\gamma^{mL}\Pr(h)(-1)^{|h|}$, where $\Pr(h)$ is the product of the per-qubit probabilities of Theorem~\ref{thm:one} and $|h|$ the total weight. Moving the Clifford operations to the right, the term of $h$ is $F_h\rho_WF_h^\dagger$ with $\rho_W=W\rho W^\dagger$, $W=W_1\cdots W_{L-1}$, and the Pauli string
\[
F_h=E_1\cdot V_1(E_2)\cdot V_2(E_3)\cdots V_{L-1}(E_L),\qquad V_j(E)=(W_1\cdots W_j)\,E\,(W_1\cdots W_j)^\dagger .
\]
As in Theorem~\ref{thm:one}, the eigenvalue of $M(\rho)$ on the syndrome $s$ of the stabilizer state $\rho_W$ is $\gamma^{mL}$ times the signed probability of the histories $h$ with $F_h$ of syndrome $s$. So $\norm{M(\rho)}_1\ge\gamma^{mL}(2P-1)$, where $P$ is the probability that a random history is the most likely one in its syndrome class, with one fixed representative per class in case of ties.

Now take $W_1,\dots,W_{L-1}$ uniformly random Cliffords and $\rho$ a uniformly random stabilizer state, all independent. Then $\rho_W$ is uniformly random and independent of the $W_l$. For histories $h\ne h'$ let $k$ be the first layer with $E_k\ne E'_k$. Up to a phase, $F_hF_{h'}^\dagger=V_{k-1}\bigl(E_kE'_k\cdot W_k(R)\bigr)$, where $R$ is a Pauli string fixed by $W_{k+1},\dots,W_{L-1}$ and the later errors ($R=I$ if $k=L$), and $W_k(R)=W_kRW_k^\dagger$. If $R=I$, this is a non-identity Pauli string determined by the $W_l$, hence independent of $\rho_W$. Otherwise $W_k(R)$ is uniform over the $4^m-1$ non-identity strings, so the product is uniform over the $4^m-1$ strings other than $V_{k-1}(E_kE'_k)$, a set that may contain $I$. In both cases the probability that it lies in the stabilizer group of $\rho_W$, that is, that $h$ and $h'$ have the same syndrome, is at most $2^m/(4^m-1)\le\tfrac43\,2^{-m}$.

Histories with $\Pr(h)\ge2^{-mL(H+\delta)}$ carry probability $1-o(1)$, and each has at most $2^{mL(H+\delta)}$ competitors $h'$ with $\Pr(h')\ge\Pr(h)$. So the expected failure probability $1-P$ is at most $o(1)+\tfrac43\,2^{-m(1-L(H+\delta))}$, which tends to $0$ for $\delta<1/L-H$. Hence some choice of $W_l$ and $\rho$ gives $P=1-o(1)$, and $S\ge\norm{M(\rho)}_1/q^L\ge\gamma^{mL}(2P-1)/q^L$.
\end{proof}

\begin{proposition}\label{prop:deep}
Every circuit of $L$ layers on $n$ qubits has $S(U_1,\dots,U_L)\le2^{(n-1)/2}q^{-nL}$, and identity layers give $S\ge q^{-nL}$. Hence the per-qubit-layer rate $\lim_n(\max S)^{1/(nL)}$ lies between $q^{-1}$ and $2^{1/(2L)}q^{-1}$ for every $L$, tends to $q^{-1}$ as $L\to\infty$, and is below $\gamma$ once $2^{1/(2L)}<1+\eps/2$, that is for
\[
L>\frac{\ln2}{2\ln(1+\eps/2)}.
\]
Beyond this depth the eigenbasis measurement of Proposition~\ref{prop:opt} has an exponentially smaller spread than probabilistic error cancellation.
\end{proposition}

\begin{proof}
In the Pauli basis $(\cD^{-1})^{\otimes n}$ multiplies the component of a Pauli string of weight $w$ by $q^{-w}\le q^{-n}$, and conjugation by a unitary preserves the Hilbert-Schmidt norm, so $\norm{\cN^{-1}X}_2\le q^{-nL}\norm{X}_2$. With $\norm{Y}_1\le2^{n/2}\norm{Y}_2$ and $\norm{\psi-\phi}_2=\sqrt2$ for orthogonal pure states this gives the upper bound. For the lower bound, $\mathrm{GHZ}^+-\mathrm{GHZ}^-$ has only Pauli components of weight $n$, so with identity layers $\cN^{-1}$ multiplies it by $q^{-nL}$.
\end{proof}

\begin{corollary}\label{cor:blocks}
Split the $L$ layers into consecutive blocks of $k_1,\dots,k_B$ layers, with identity layers inside a block and Clifford layers between blocks, and put $\eps_k=1-q^k$. Write $H(\eps)=h(p)+p\log_23$ with $p=3\eps/(2(2+\eps))$ and $\gamma(\eps)=(1+\eps/2)/(1-\eps)$. If $\sum_bH(\eps_{k_b})<1$, then the maximum of $S$ over circuits of $L$ layers is at least
\[
\prod_{b=1}^B\gamma(\eps_{k_b})^{\,n-1}\,\frac{1-o(1)}{q^L}.
\]
\end{corollary}

\begin{proof}
A block of $k$ noise layers with identity layers in between is one layer of local depolarizing noise of rate $\eps_k$, so the block circuit is a circuit of $B$ layers with layer-dependent noise. The proof of Theorem~\ref{thm:layers} goes through with layer-dependent error distributions: the coefficient sum of layer $b$ is $\gamma(\eps_{k_b})^m$, and the typical set of histories has probability $1-o(1)$ and size at most $2^{m(\sum_bH(\eps_{k_b})+\delta)}$.
\end{proof}

Maximizing over partitions (program \texttt{window.py}, see Section~\ref{sec:lean}) gives, at $\eps=0.01$, lower bounds on the per-qubit-layer rate of $1.004979\,q^{-1}$, $1.004727\,q^{-1}$, $1.004143\,q^{-1}$ and $1.004009\,q^{-1}$ at $L=14$, $20$, $30$ and $33$, against $\gamma q=1.005$ and the bound $q^{-1}$ of Proposition~\ref{prop:deep}. At $\eps=0.01$ probabilistic error cancellation has the optimal exponent for every $L\le13$ (Theorem~\ref{thm:layers}) and not for $L\ge70$ (Proposition~\ref{prop:deep}); at $\eps=0.001$ the two depths are $99$ and $694$. The depth bound $1/H$ is $13.28$ at $\eps=0.01$, $37.6$ at $\eps=0.003$ and $99.5$ at $\eps=0.001$; it grows like $1/(p\log_2(1/p))$ as $\eps\to0$.

\section{Amplitude damping}\label{sec:ad}

Proposition~\ref{prop:opt} holds for every invertible noise map, so it applies to other noise models.

\begin{proposition}\label{prop:ad}
For one layer of amplitude damping $\mathcal A_g$ on each qubit, with Kraus operators $\mathrm{diag}(1,\sqrt{1-g})$ and $\sqrt g\,\ketbra01$ and $0<g<1$, the optimal maximum spread of an unbiased one-copy protocol satisfies
\[
\Bigl(\frac{1+g}{1-g}\Bigr)^{n-1}\frac1{1-g}\;\le\;S_n\;\le\;\Bigl(\frac{1+g}{1-g}\Bigr)^n
\]
for every $n$. So it is $\Theta\bigl(((1+g)/(1-g))^n\bigr)$ at every damping rate, and probabilistic error cancellation with the decomposition below has the optimal exponent.
\end{proposition}

\begin{proof}
\emph{Upper bound.} $\mathcal A_g^{-1}=\frac1{1-g}\mathcal P-\frac g{1-g}\mathcal R$, where $\mathcal P$ is the phase-damping channel that multiplies the off-diagonal entries by $\sqrt{1-g}$ and $\mathcal R(\rho)=\tr(\rho)\ketbra00$ is the reset channel. Both sides fix the diagonal map $z\mapsto(z-g)/(1-g)$ of the Bloch component and scale the transverse components by $1/\sqrt{1-g}$. The coefficient sum is $(1+g)/(1-g)$ per qubit.

\emph{Lower bound.} $\mathcal A_g^{-1}(\ketbra11)=\frac1{1-g}\ketbra11-\frac g{1-g}\ketbra00$ has trace norm $(1+g)/(1-g)$, and $\mathcal A_g^{-1}(Z)=Z/(1-g)$. The pair $\psi=\ket{1\cdots1}\ket0$, $\phi=\ket{1\cdots1}\ket1$ gives the stated value.
\end{proof}

Unlike local depolarizing noise, here a product state attains the exponent.

\section{Numerical observations}\label{sec:num}

These observations are numerical and are not used in the proofs above.

\paragraph{Small $n$.} A local search over orthogonal pure pairs (\texttt{spread2.py}) gives $S_1=1/q$, $S_2=1/q^2$ and $S_3=(3-q^2)/(2q^3)$, where the value for $n=3$ is attained by a Bell pair on two qubits with the third qubit flipped (checked in \texttt{checks.py}). For $n=4,5$ the search gives values that agree with $(7-3q^2)/(4q^4)$ and $(9-5q^2)/(4q^5)$ at $\eps=0.01$, $0.1$, $0.3$. The lower bound $S_3\ge(3-q^2)/(2q^3)$ in Table~\ref{tab:results} is this Bell construction.

\paragraph{States with large inverse norm.} Among states, the largest per-qubit rate $\norm{(\cD^{-1})^{\otimes m}(\rho)}_1^{1/m}$ found is attained by a Bell pair for $m=2$, a GHZ state for $m=3$, and a state with stabilizer weight enumerator $1+45z^4+18z^6$ for $m=6$ (\texttt{ralt.py}). Random stabilizer states (\texttt{randstab.py}) reach $1.02491\,q^{-1}$ at $\eps=0.05$ and $1.04906\,q^{-1}$ at $\eps=0.1$ for $m=16$, against $\gamma q=1.025$ and $1.05$.

\paragraph{Layers.} For $L$ layers (\texttt{layered.py}, random Clifford layers and random stabilizer inputs), the per-qubit-layer rate $\norm{M(\rho)}_1^{1/(mL)}$ for $m=16$ is $1.00990\,q^{-1}$ at $\eps=0.02$, $L=2$ and $1.02330\,q^{-1}$ at $\eps=0.05$, $L=2$, against $\gamma q=1.01$ and $1.025$, and it increases with $m$ in both cases.

\section{Formal verification}\label{sec:lean}

The Lean~4 library \texttt{MitigationExponent} (folder \path{laif/depolarizing-mitigation-exponent/lean} of the repository \url{https://github.com/ssenge/LAIF}) checks the coefficient and counting steps of the proofs. Its axiom report covers $25$ declarations, which use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It builds with Lean v4.36.0-rc1 and Mathlib at revision
\begin{center}\footnotesize\texttt{d875a8de5222f62cf1c2fafc7984588adadc990a}.\end{center}
The library contains the following.
\begin{itemize}
\item The coefficients of the decomposition of $\cD^{-1}$: $c_I+3c_X=1$ and $c_I-c_X=1/q$ (\texttt{coeff\_identity}, \texttt{coeff\_pauli}), the signs of $c_I$ and $c_X$ (\texttt{cI\_pos}, \texttt{cX\_nonpos}), and $c_X<0$ for every $0<\eps<1$ (\texttt{cX\_neg}), so the signs in the class sums are not vacuous.
\item The action of the decomposition on the Pauli basis, which is $1$ on the identity and $1/q$ on $X$, $Y$, $Z$, and $(1/q)^{w(\sigma)}$ on $n$-qubit strings of weight $w(\sigma)$ (\texttt{coeff\_action}, \texttt{string\_action}).
\item The coefficient sum $\gamma$ per qubit and $\gamma^n$ on $n$ qubits (\texttt{abs\_coeff\_sum}, \texttt{abs\_coeff\_four}, \texttt{string\_abs\_sum}), and $3|c_X|/\gamma=p$ (\texttt{perr\_eq}).
\item The factor bound of Proposition~\ref{prop:deep}: every factor $(1/q)^{w}$ is at most $(1/q)^n$, with equality at full weight (\texttt{hs\_factor\_le}, \texttt{ghz\_factor}).
\item The class inequality behind $2P-1$: for signed weights $a_h$ with $|a_h|=\Pr(h)$, each class satisfies $|\sum_{h\in s}a_h|\ge2\Pr(r_s)-\Pr(s)$, and the sum over classes is at least $2\sum_s\Pr(r_s)-\sum_h\Pr(h)$ (\texttt{class\_bound}, \texttt{syndrome\_bound}).
\item The counting and union bound of the random-coding step: at most $1/t$ outcomes have probability at least $t$, and the union bound (\texttt{card\_heavy\_le}, \texttt{union\_bound}); the collision bound $2^m/(4^m-1)\le(4/3)2^{-m}$ for $m\ge1$ and the average over a Clifford orbit (\texttt{collision\_le}, \texttt{avg\_member\_le}).
\item For Proposition~\ref{prop:ad}: the Bloch-coordinate form of the decomposition of $\mathcal A_g^{-1}$ (\texttt{ad\_decomp\_z}, \texttt{ad\_decomp\_x}), the value $(1+g)/(1-g)$ (\texttt{ad\_excited\_norm}), the ratio $1+g$ of the two bounds (\texttt{ad\_bounds\_ratio}), and the inequality $1/(1-g)<(1+g)/(1-g)$ for $0<g<1$ (\texttt{ad\_norm\_gt}), which shows that the trace norm exceeds the Pauli scale.
\item A satisfiability check of the hypotheses of the coefficient statements at $\eps=1/10$ (\texttt{hyp\_satisfiable}).
\end{itemize}
Not formalized: Proposition~\ref{prop:opt} and the operator-level steps, that is, unbiasedness, trace norms, stabilizer states, Clifford averages and typicality. Theorems~\ref{thm:one} and~\ref{thm:layers}, Proposition~\ref{prop:deep}, Corollary~\ref{cor:blocks} and Proposition~\ref{prop:ad} are proved on paper, with the steps listed above checked in Lean.

The folder \path{laif/depolarizing-mitigation-exponent/sim} of the repository holds the programs that check the paper's numbers. \texttt{checks.py} checks the Pauli decomposition, unbiasedness, the value of $S_3$ from the Bell construction, the threshold $\eps^*$, and, with \texttt{coset.py}, the eigenvalue identity and the inequality $\norm{(\cD^{-1})^{\otimes m}(\rho)}_1\ge\gamma^m(2P(\rho)-1)$ on random stabilizer states by enumeration of all Pauli strings. \texttt{layered.py} checks the eigenvalue formula for two layers against a dense computation, and \texttt{deep.py} checks both bounds of Proposition~\ref{prop:deep} for three qubits and up to four random layers. \texttt{ad.py} and \texttt{adcheck.py} check the decomposition and the bounds of Proposition~\ref{prop:ad} against dense values for $n\le4$. \texttt{window.py} computes the best block partition of Corollary~\ref{cor:blocks} by dynamic programming, \texttt{randstab.py} and \texttt{stab.py} compute per-qubit rates of random stabilizer states and of GHZ, cluster and code states, and \texttt{spread2.py} and \texttt{ralt.py} run the local searches of Section~\ref{sec:num}.

\section{Scope}\label{sec:scope}

The class is one copy and one experiment per round, that is, $(1,1)$-protocols of~\cite{Tak22}, with local depolarizing noise after each of $L$ unitary layers (one layer directly before the measurement in Theorem~\ref{thm:one}), and the worst case over input states, circuits and observables. Protocols that use several copies jointly or several noise levels, and a fixed circuit or a fixed observable, are not covered. The cost measure is the estimator spread; bounds on the variance are in~\cite{TSY22}.

For $L$ layers with $1/H\le L\le\ln2/(2\ln(1+\eps/2))$ it is not determined whether the rate is $\gamma$. For $\eps\ge\eps^*$ and one layer it is not determined either: for $\eps=0.3$ random stabilizer states with $m=16$ reach a per-qubit rate of $1.1246\,q^{-1}$, against $\gamma q=1.15$.

Theorems~\ref{thm:one} and~\ref{thm:layers}, Proposition~\ref{prop:deep}, Corollary~\ref{cor:blocks} and Proposition~\ref{prop:ad} are stated for the worst case over circuits and states, and the lower bounds are existence statements: they exhibit stabilizer states and Clifford layers but do not identify them explicitly.

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content. The Lean files and scripts that check parts of the results are in the repository named in the paper.


\begin{thebibliography}{9}
\bibitem{Tak22} R. Takagi, S. Endo, S. Minagawa, M. Gu. Fundamental limits of quantum error mitigation. npj Quantum Information 8, 114 (2022), arXiv:2109.04457.
\bibitem{TSY22} K. Tsubouchi, T. Sagawa, N. Yoshioka. Universal cost bound of quantum error mitigation based on quantum estimation theory. arXiv:2208.09385.
\bibitem{TBG17} K. Temme, S. Bravyi, J. M. Gambetta. Error mitigation for short-depth quantum circuits. arXiv:1612.02058.
\bibitem{EBL18} S. Endo, S. C. Benjamin, Y. Li. Practical quantum error mitigation for near-future applications. arXiv:1712.09271.
\bibitem{BDSW96} C. H. Bennett, D. P. DiVincenzo, J. A. Smolin, W. K. Wootters. Mixed state entanglement and quantum error correction. arXiv:quant-ph/9604024.
\end{thebibliography}
\end{document}